\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor,hyperref}
\definecolor{ink}{RGB}{27,64,96}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink,
pdftitle={Four prescribed signs and recurrent low root counts in Littlewood polynomials}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\G}{\mathcal G}
\newcommand{\A}{\mathcal A}
\newcommand{\code}[1]{\texttt{\small #1}}
\allowdisplaybreaks[2]
\title{Four prescribed signs and recurrent low root counts\\in Littlewood polynomials}
\author{Xiru An (dawncx0825)\\[2pt]\small JSP-000417 \quad $\cdot$ \quad Erd\H{o}s problem 521}
\date{Revised 4 January 2027}
\hypersetup{pdfauthor={Xiru An (dawncx0825)}}
\begin{document}
\maketitle
\begin{abstract}
We give another proof of the known negative answer to Erd\H{o}s
problem 521, following Ming-Chih Kao's sign-walk method. We consider
all truncations of a single random power series with independent fair
signs. With probability at least $9/800000000$,
infinitely many odd degrees $n$ have fewer than $0.63\log n+2$ real
roots counted with multiplicity. We prescribe four leading signs to
give a common positive buffer for two reversed walks. A four-point
formula estimates their joint survival probability. In the other
direction, a Fourier estimate on a parity lattice controls the number
of sign changes after two polynomial convolutions. A second-moment
inequality for a divergent convolution kernel turns the finite estimates
into recurrence. The Lean 4 formalization treats both distinct roots
and roots counted with multiplicity.
\end{abstract}

\section{The coupled problem}

Let $\Omega=\{-1,1\}^{\N}$ have the product probability law of fair
signs $\varepsilon_i$, with $\N=\{0,1,\ldots\}$. For each $n$ let
\[
 P_n(X)=\sum_{i=0}^{n}\varepsilon_i X^i,\qquad
 R_n=\#\{x\in\R:P_n(x)=0\},\qquad
 M_n=\sum_{x\in\R}\operatorname{ord}_x(P_n).
\]
The same sign sequence determines the polynomials at every degree.
The question in \cite{ep,fc} asks whether $R_n/\log n$ tends to
$2/\pi$ almost surely. All logarithms are natural.

\paragraph{Earlier results.}
The answer is known to be negative. For independent fair signs,
the April 2026 manuscript on Kac polynomials~\cite[Corollary~1.4 and
Section~7]{kac} gives $\liminf R_n/\log n\le 1/\pi$ with positive
probability. Chen, Liu, Peng, Wang and Zhang~\cite[Theorem~1.2,
Corollary~1.3 and Section~4.1]{chen} determine the full limit set.
Their lower-limit argument gives, almost surely,
\[
 \liminf_{\substack{n\to\infty\\n\ \mathrm{odd}}}\frac{R_n}{\log n}
 =\liminf_{\substack{n\to\infty\\n\ \mathrm{odd}}}\frac{M_n}{\log n}
 =\frac{1}{\pi}.
\]
Since $1/\pi<0.63$, this implies the recurrence in
Theorem~\ref{th:main} with probability one.

Ming-Chih Kao's Lean development~\cite[Parts~6 and~7]{kao} already
proves \eqref{eq:drop} for infinitely many odd degrees with probability
at least $1/720000$. In the proof of \code{limsup\_Hev\_pos}, the
choice $c=(4/\pi)/60$ and $A=(20/\pi)^2$ gives
$c^2/(8A)=1/720000$. Theorem~\ref{th:main} and
Corollary~\ref{cor:main} below give a further proof of known results.

\begin{theorem}\label{th:main}
There is a measurable event of probability at least $9/800000000$ on
which
\begin{equation}\label{eq:drop}
 M_n<0.63\log n+2
\end{equation}
for arbitrarily large odd $n$.
\end{theorem}

\begin{corollary}\label{cor:main}
Neither $R_n/\log n$ nor $M_n/\log n$ tends almost surely to $2/\pi$.
\end{corollary}
\begin{proof}
The two counts satisfy $R_n\le M_n$. On any path where either ratio
tends to $2/\pi$, that ratio eventually exceeds $0.631$, since
$\pi<3.15$. Once $\log n\ge2000$, this excludes \eqref{eq:drop}.
Hence the paths on which the specified limit holds miss an event of
positive probability.
\end{proof}

A single positive-probability obstruction suffices for this corollary.
We do not infer that a limit fails to exist almost surely. The lower
bound in Theorem~\ref{th:main} is deliberately conservative.

\paragraph{Comparison with Kao's argument.}
We follow Kao in reading the signs in both directions, controlling the
variation of integrated partial sums and using a second moment across
degrees. Kao estimates the quadrant walk by ballot counts and controls
crossings by a thin-wedge estimate~\cite[Parts~1, 3 and~4]{kao}.
Here we fix the four highest coefficients, in descending order, to
$(1,1,1,-1)$. This gives both reversed walks a buffer of two after
four steps. For the remaining pairs, a boundary recursion expresses
the quadrant tail as a sum of four unrestricted endpoint probabilities
(Lemma~\ref{lem:cone-tail}). We bound crossing probabilities by
exponentially tilting individual lattice masses and summing them over
the admissible parity classes (Sections~\ref{sec:fourier}
and~\ref{sec:atoms}). The probability bound we obtain is weaker than
Kao's. The accompanying Lean development implements these steps over Mathlib.

\section{A rank bound after two convolutions}\label{sec:rank}

For a sequence $b_i$ let $C b(j)=\sum_{i=0}^{j}b_i$ and let
$C^2b=C(Cb)$. Put
\[
 d(x,y)=\ind_{\{x\le0<y\}\,\cup\,\{x\ge0>y\}},
 \qquad V_p(b)=\sum_{j=0}^{p-1} d(b_j,b_{j+1}).
\]
A weak crossing is charged at the step that enters the new nonzero
sign. The departing value may be zero.

\begin{lemma}\label{lem:rank}
Suppose a finite real coefficient sequence $c$ is extended by zeros.
Let $p\ge0$ and suppose that whenever $p\le k<j$ and $c_k\ge0$, we
have $c_j\ge0$. The number of variations after deleting zeros is at
most $V_p(c)+1$.
\end{lemma}
\begin{proof}
Attach to index $i$ the nondecreasing integer rank
\[
 r(i)=V_{\min(i,p)}(c)+\ind_{\{\exists h,\ p\le h\le i,\ c_h>0\}}.
\]
Take consecutive nonzero entries $c_i,c_j$, $i<j$, of opposite signs.
If $j\le p$, then $c_{j-1}$ is zero or equals $c_i$, and the first
term in the rank rises. If $j>p$ and $c_j<0$, then $c_i>0$ and
$c_{j-1}\ge0$, contradicting the hypothesis at $j-1$.
So $c_i<0<c_j$. No positive coefficient can occur in $[p,i]$, and
the second term rises. Each variation costs at least one unit of rank,
which proves the assertion. This argument also applies to a sequence
with empty support.
\end{proof}

\begin{proposition}\label{prop:smooth}
Write $P(X)=\sum_{i=0}^{n}b_iX^i$ and extend $b_i$ by zero for $i>n$.
Suppose $P\ne0$, $0\le p\le n$, and
\begin{align}
 Cb(i)&\ge1 &&(p\le i\le n),\label{eq:left}\\
 \sum_{i=l}^{n} b_i&\ge0 &&(0\le l\le n).\label{eq:right}
\end{align}
The number of positive roots of $P$, with multiplicity, is at most
$V_p(C^2b)+1$.
\end{proposition}
\begin{proof}
Choose an integer $L\ge n$ with
\[
 L\ge p+\sum_{i<p}|Cb(i)|.
\]
Put $B=P(1+X+\cdots+X^L)$ and $Q=B(1+X+\cdots+X^L)$. Denote their
coefficients by $b'_i,c_i$ respectively. Multiplication by the geometric
sum sends a sequence $a$ to the sequence with $j$th entry
$\sum_{i=\max(0,j-L)}^j a_i$. In particular, for $i\le L$,
$b'_i=Cb(i)$ and $c_i=C^2b(i)$. By \eqref{eq:left}, $b'_i\ge1$
for $p\le i\le L$, including the constant segment beyond $n$. For
$i>L$, the formula for $b'_i$ gives a suffix in \eqref{eq:right}
or an empty sum. Thus $b'_i\ge0$ for all $i\ge p$.

The sequence $c_i$ is nondecreasing on $[p,L]$. If $j>L$ and
$j-L\ge p$, all entries contributing to $c_j$ are nonnegative. In the
remaining case $j-L<p$, partition the interval $[j-L,j]$ at $p$ and
$L$. The sum over $[j-L,p)$ is at least $-\sum_{i<p}|Cb(i)|$, the
sum over $[p,L)$ is at least $L-p$, and the last part is nonnegative.
Hence $c_j\ge0$ for every $j>L$. The hypothesis of Lemma~\ref{lem:rank}
holds, and its first $p$ terms count $V_p(C^2b)$. Descartes' rule of
signs applied to $Q$ finishes the proof, since every positive root of
$P$ occurs in $Q$ with at least its original multiplicity.
\end{proof}

Set $\varepsilon'_i=-(-1)^i\varepsilon_i$. The polynomial of the primed
string is $-P_n(-X)$, and neither polynomial vanishes at zero.
Factoring at each root shows that the positive-root counts of these
two polynomials add to $M_n$. For a sign sequence $e$, define
\begin{align}
 W_j(e)&=\sum_{i=0}^{j+1}(j+1-i)e_i,& S_j(e)&=\sum_{i=0}^{j+1}e_i,
 \label{eq:crossvars}\\
 D_j(e)&=\{W_j(e)\le0<W_j(e)+S_j(e)\}
    \cup\{W_j(e)\ge0>W_j(e)+S_j(e)\}.\notag
\end{align}
We use $D_j$ for the event on the original string. Expanding the double
sum gives $C^2e(j)=W_j(e)$ and $C^2e(j+1)=W_j(e)+S_j(e)$. If
\eqref{eq:left}--\eqref{eq:right} hold for both strings, Proposition~\ref{prop:smooth}
gives
\begin{equation}\label{eq:two}
 M_n\le Z_p+2,\qquad
 Z_p=\sum_{j<p}\bigl(\ind_{D_j(\varepsilon)}+\ind_{D_j(\varepsilon')}\bigr).
\end{equation}
Each summand depends on the first $j+2$ signs only.

\section{Quadrant tails from four unrestricted endpoints}\label{sec:cone}

Let $(x_j,y_j)$, $j\ge 0$, be pairs of independent fair signs, all
independent across $j$. Starting at $(U_0,V_0)=(0,0)$, take the steps
\[
 (U_{j+1}-U_j,V_{j+1}-V_j)
   =\left(\frac{x_j+y_j}{2},\frac{x_j-y_j}{2}\right).
\]
Each of the four unit coordinate steps has probability $1/4$.
Write $Q_k$ for the event $U_j,V_j\ge 0$ for every $0\le j\le k$,
and $Q_k(m)=Q_k\cap\{U_k\ge m,V_k\ge m\}$ for $m\in\N$.
We shall compute the two-coordinate tail on $Q_k$ by looking only at
four endpoint probabilities of the unrestricted walk.

\subsection{The boundary recursion}
Let $p_k(z)$ be the probability that a sum of $k$ independent fair signs
equals the integer $z$. Thus $p_0(z)=\ind_{\{z=0\}}$ and
\begin{equation}\label{eq:cone-p}
 p_{k+1}(z)=\tfrac12\bigl(p_k(z-1)+p_k(z+1)\bigr),\qquad
 p_k(-z)=p_k(z).
\end{equation}
Define, for arbitrary integers $a,b$,
\[
 F_k(a,b)=p_k(a+b)p_k(a-b),\qquad
 T_k(a,b)=\sum_{i=0}^1\sum_{j=0}^1 F_k(a+i,b+j).
\]
Indeed $F_k$ is the unrestricted probability of endpoint $(a,b)$,
since $U_k+V_k$ and $U_k-V_k$ sum the two independent sign streams.

\begin{lemma}\label{lem:cone-tail}
For $a,b\in\N$ one has
\[
 \Prob(Q_k\cap\{U_k\ge a,V_k\ge b\})=T_k(a,b).
\]
\end{lemma}
\begin{proof}
Write $\mathcal T_k(a,b)$ for the left side. Let $a^- = \max(a-1,0)$
and define $b^-$ in the same way. Conditioning on the last step gives
\[
 4\mathcal T_{k+1}(a,b)=\mathcal T_k(a^-,b)+\mathcal T_k(a,b^-)+\mathcal T_k(a,b+1)+\mathcal T_k(a+1,b).
\]
For example, after a positive horizontal step the previous horizontal
coordinate must be at least $a-1$, and survival already makes it
nonnegative. The endpoint inequalities include the final survival test.

The unrestricted function $F_k$ satisfies the same recursion on
$\Z^2$ without truncating the predecessor coordinates. This follows
by multiplying the two instances of~\eqref{eq:cone-p}. By translation
and addition the unrestricted recursion holds for $T_k$ as well.
Symmetry of $p_k$ makes $F_k$ even in each coordinate. Thus
$T_k(-1,b)=T_k(0,b)$ and $T_k(a,-1)=T_k(a,0)$, so the unrestricted
recursion for $T_k$ agrees with the truncated recursion on $\N^2$.
At time zero both sides equal one at $(0,0)$ and vanish elsewhere
on $\N^2$. Induction proves the identity.
\end{proof}

In particular, for every $m\ge0$,
\begin{equation}\label{eq:cone-diag}
 \Prob(Q_k(m))=p_k(2m)p_k(0)+2p_k(2m+1)p_k(1)+p_k(2m+2)p_k(0).
\end{equation}
The identity keeps both parities of $k$ in the same formula.

\subsection{Central masses and survival}

The one-dimensional recursion implies
\begin{equation}\label{eq:cone-ratio}
 (k+i+2)p_k(i+2)=(k-i)p_k(i) \qquad(i\in\Z).
\end{equation}
For $k=0$ both sides vanish. In passing to $k+1$, add the identities
for $i-1$ and $i+1$ at time $k$, and use~\eqref{eq:cone-p}.
In detail, twice the difference of the two sides at $(k+1,i)$
equals the sum of the differences at $(k,i-1)$ and $(k,i+1)$.
There is no division by a potentially zero mass.
Taking $i=0$ gives
\begin{align}
 p_{k+1}(0)&=p_k(1),&
 p_{k+1}(1)&=\frac{k+1}{k+2}p_k(0),\label{eq:cone-around}\\
 \Prob(Q_k)&=2\left(\frac{k+1}{k+2}p_k(0)^2+p_k(1)^2\right).
 \label{eq:cone-surv}
\end{align}
Here the last identity follows from~\eqref{eq:cone-diag} with $m=0$.

Put $b_j=p_{2j}(0)$. We have $b_0=1$,
$b_{j+1}=(2j+1)b_j/(2j+2)$ and $p_{2j}(1)=0$.
For the partial Wallis product
\[
 \mathcal W_j=\prod_{i=0}^{j-1}
          \frac{2i+2}{2i+1}\frac{2i+2}{2i+3}
\]
the recursion yields $(2j+1)b_j^2\mathcal W_j=1$. Each factor is at least one,
so $\mathcal W_j\ge1$. The finite Wallis bounds are
\[
 \frac{2j+1}{2j+2}\frac{\pi}{2}\le \mathcal W_j\le\frac{\pi}{2}.
\]
To see them, set $J_r=\int_0^{\pi/2}\sin^r t\,dt$.
Integration by parts gives $J_{r+2}=(r+1)J_r/(r+2)$.
Thus $J_{2j}=\pi b_j/2$ and $J_{2j+1}=1/((2j+1)b_j)$,
so $\mathcal W_j=(\pi/2)J_{2j+1}/J_{2j}$. Now use
$J_{2j}\ge J_{2j+1}\ge J_{2j+2}$.
Consequently
\begin{equation}\label{eq:cone-wallis}
 \frac{2/\pi}{2j+1}\le b_j^2\le
 \frac{2}{\pi}\frac{2j+2}{(2j+1)^2},\qquad b_j^2\le\frac1{2j+1}.
\end{equation}

\begin{lemma}\label{lem:cone-loss}
For all $k,m\in\N$,
\begin{align}
 \frac{4/\pi}{k+2}&\le \Prob(Q_k)\le\frac{4/\pi}{k+1},
 & \Prob(Q_k)&\le\frac{2}{k+1},\label{eq:cone-bounds}\\
 \Prob(Q_k)-\Prob(Q_k(m))&\le\frac{12m^2}{(k+1)^2}.\label{eq:cone-loss}
\end{align}
\end{lemma}
\begin{proof}
For $k=2j$, equation~\eqref{eq:cone-surv} gives
$2(k+1)b_j^2/(k+2)$, and~\eqref{eq:cone-wallis} gives all three
estimates. For $k=2j+1$, the same probability is $2b_{j+1}^2$
by~\eqref{eq:cone-around}. Use~\eqref{eq:cone-wallis} at $j+1$
and $(k+3)(k+1)\le(k+2)^2$ for the sharper upper bound.

For $i\ge0$, equation~\eqref{eq:cone-ratio} gives
\[
 0\le (k+1)\bigl(p_k(i)-p_k(i+2)\bigr)\le2(i+1)p_k(i).
\]
Sum over $i,i+2,\ldots,i+2m-2$ and bound every mass on the right
by $p_k(i)$. This yields
\[
 (k+1)\bigl(p_k(i)-p_k(i+2m)\bigr)
 \le 2m(i+m)p_k(i)\le6m^2p_k(i)\qquad(0\le i\le2),
\]
where the last inequality is immediate for $m=0$ and otherwise uses
$i+m\le3m$. Subtract~\eqref{eq:cone-diag} at $m$ from its value at
zero and apply these three bounds with multipliers $p_k(0),2p_k(1),p_k(0)$.
The total loss is at most $6m^2\Prob(Q_k)/(k+1)$, proving
\eqref{eq:cone-loss}.
\end{proof}

\begin{theorem}\label{th:cone}
For every $k\in\N$,
\[
 \Prob(Q_k)\le\frac2{k+1},\qquad \Prob(Q_k)\le\frac{1.28}{k+1}.
\]
If $k\ge200$ and $m^2\le k/10000$, then
$\Prob(Q_k(m))\ge1.26/(k+1)$.
\end{theorem}
\begin{proof}
Use $3.14<\pi<3.15$ in~\eqref{eq:cone-bounds}. The lower estimate
with the endpoint constraint follows from~\eqref{eq:cone-loss} and
\[
 (k+1)\Prob(Q_k(m))\ge
 1.269\frac{k+1}{k+2}-\frac{12m^2}{k+1}
 \ge 1.269\frac{201}{202}-0.0012>1.26.\qedhere
\]
\end{proof}

\section{A tilted two-dimensional Fourier bound}\label{sec:fourier}

Fix $m=k+2$. The two coordinates that govern a crossing are
\[
 W=W_k=\sum_{i=0}^{m-1}(m-1-i)\varepsilon_i,\qquad
 S=S_k=\sum_{i=0}^{m-1}\varepsilon_i .
\]
A crossing forces $WS\le0$. This sign restriction lets us introduce an
exponential weight that penalizes large $|S|$ while retaining the
correct scale of a lattice atom.

\begin{theorem}\label{th:atom}
For all sufficiently large $m$ and every pair of real numbers $w,s$
satisfying $ws\le0$,
\[
 \Prob(W=w,\ S=s)\le
 \frac{2.26}{m^2}\exp(-2s^2/m)+\exp(-m/10^6).
\]
The threshold for $m$ is independent of $w,s$.
\end{theorem}

\subsection{Extracting one atom}
Let $I=[-\pi/2,\pi/2]$. For real $r,a$ define
\[
 C(r,a)=\frac{e^{r+ia}+e^{-r-ia}}{2},\quad
 K_{u,v}(x,y)=\prod_{j=0}^{m-1}|C(uj+v,xj+y)|,\quad
 L=\frac12\sum_{j=0}^{m-1}(uj+v)^2 .
\]
Here $i$ in the exponent denotes the imaginary unit. For any real $u,v$,
\begin{equation}\label{eq:invatom}
 \pi^2 e^{uw+vs}\Prob(W=w,S=s)
 \le \int_I\int_I K_{u,v}(x,y)\,dy\,dx .
\end{equation}
Indeed, an unattained pair has zero mass. Otherwise both $W-w$ and
$S-s$ are even integers for every choice of signs, since flipping any
one sign changes each sum by an even integer. For even integers $b$,
$\int_I e^{ibx}\,dx$ equals $\pi$ when $b=0$ and zero otherwise.
Consequently the double integral of
\[
  e^{-i(xw+ys)}\,\E\!\left[e^{(u+ix)W+(v+iy)S}\right]
\]
is exactly the left side of \eqref{eq:invatom}. The expectation is a
finite sum over words of length $m$, each of mass $2^{-m}$. Reversing
the order of the weights gives the product of the $m$ factors
$C(uj+v,xj+y)$. The triangle inequality proves \eqref{eq:invatom}.

Assume $|uj+v|\le0.01$ for $0\le j<m$. We claim
\begin{equation}\label{eq:tiltedwave}
 K_{u,v}(x,y)\le\exp\{L-0.499 H(x,y)\},\qquad
 H(x,y)=\sum_{j=0}^{m-1}\sin^2(xj+y).
\end{equation}
In fact $|C(r,a)|^2=\cosh^2 r-\sin^2 a$. Comparing the power series
using $(2l)!\ge2^l l!$ gives $\cosh r\le e^{r^2/2}$.
For $|r|\le0.01$ we have $e^{r^2}\le(1-r^2)^{-1}\le1.001$, so
$0.998 e^{r^2}\le1$. Thus
\[
 |C(r,a)|^2\le e^{r^2}(1-0.998\sin^2 a)
 \le \exp(r^2-0.998\sin^2 a).
\]
Taking square roots and multiplying proves the claim.

\subsection{Locating the part of the square that contributes}
For $m\ge100$ and $x,y\in I$, at least one of the following holds:
\begin{align}
 H(x,y)&\ge m/10^7,\label{eq:wavefar}\\
 0.499 H(x,y)&\ge 0.041m^3x^2+
       0.495m\big(y+(m-1)x/2\big)^2.\label{eq:wavenear}
\end{align}
First suppose $m|x|\ge0.02$. Choose $d=1$ if $|x|\ge0.004$ and
$d=\lceil0.004/|x|\rceil$ otherwise. In the second case
$0.004\le d|x|<0.008\le m|x|/2$. In either case $2d\le m$ and
$|\sin(dx)|\ge0.002$, using $|\sin t|\ge|t|/2$ on $I$.
The sine subtraction formula gives
\[
 \sin^2(dx)\le
 2\big(\sin^2(x(j+d)+y)+\sin^2(xj+y)\big).
\]
Sum for $0\le j<m-d$. Each term of $H$ occurs at most twice, so
$4H\ge(m/2)(0.002)^2$, which implies \eqref{eq:wavefar}.

Now let $m|x|<0.02$. If $|y|\ge0.06$ then
$|\sin(xj+y)|\ge|\sin y|-|xj|\ge0.01$, again sufficient.
Otherwise $|xj+y|\le0.08$. The bound $|t-\sin t|\le |t|^3/6$
gives $|\sin t|\ge0.998|t|$ in this range, hence
$\sin^2 t\ge0.995 t^2$. The exact identity
\begin{equation}\label{eq:centeredsq}
 \sum_{j=0}^{m-1}(xj+y)^2
 =m\big(y+(m-1)x/2\big)^2+(m^3-m)x^2/12
\end{equation}
follows by summing the first two powers of $j$.
Multiplying by $0.499\cdot0.995$ and using $m\ge100$ gives
\eqref{eq:wavenear}.

\subsection{Integrating and choosing the weights}
In \eqref{eq:tiltedwave} we may now bound $e^{-0.499 H}$ everywhere by
the sum of $e^{-m/(3\cdot10^7)}$ and the exponential of the negative
right side of \eqref{eq:wavenear}. For the second integrand, extend
each integration interval to the real line, first in $y$ and then in
$x$. Translation by $(m-1)x/2$ in the inner integral does not affect its
value. The Gaussian formula gives
\[
 \int_I\int_I K_{u,v}(x,y)\,dy\,dx
 \le e^L\left(
 \sqrt{\frac{\pi}{0.495m}}\sqrt{\frac{\pi}{0.041m^3}}
 +\pi^2 e^{-m/(3\cdot10^7)}\right).
\]
The product of square roots is at most $2.24\pi^2/m^2$, using
$\pi>3.14$. For all sufficiently large $m$ the exponential in the
last term is at most $0.01/m^2$, since $x^2e^{-x}\to0$.
It follows from \eqref{eq:invatom} that
\begin{equation}\label{eq:uniftilt}
 \Prob(W=w,S=s)\le \frac{2.25}{m^2}\exp(L-uw-vs).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:atom}]
Set $z=s$ if $|s|\le0.001m$, and otherwise take $z$ with the sign of
$s$ and magnitude $0.001m$. Choose
\[
 u=-6z/m^2,\qquad v=4z/m .
\]
Then $|uj+v|\le0.01$ throughout the product. Since $wz\le0$ and
$zs\ge z^2$, we have $uw\ge0$ and $vs\ge4z^2/m$. By
\eqref{eq:centeredsq},
\[
 L=\frac{2z^2}{m}+\frac{3z^2}{m^2}+\frac{3z^2}{m^3}.
\]
For $z=s$ this gives $L-uw-vs\le-2s^2/m+0.001$. The first term
of the asserted bound then follows from \eqref{eq:uniftilt} and
$2.25e^{0.001}<2.26$. In the other case the exponent is at most
$-2m/10^6+6/10^6\le-m/10^6$. Since $2.25/m^2\le1$, the second
term suffices. All estimates are uniform in the specified quadrant.
\end{proof}

\section{Summing the lattice atoms}\label{sec:atoms}

Fix $k$ and write $m=k+2$, $W=W_k$ and $S=S_k$. Recall that a crossing means
\[
 D_k=\{W\le0<W+S\}\ \cup\ \{W\ge0>W+S\}.
\]
The weak inequality at $W=0$ matters for the lattice count. We give the details of passing from the point masses in Theorem~\ref{th:atom} to the bound for the whole event.

\begin{lemma}[Parity cover]\label{lem:parity-cover}
Write $e_r=r\bmod 2$ and $b=\sum_{a=0}^{m-1}a$. For each outcome in $D_k$ there exist $\sigma\in\{-1,1\}$ and integers $0\le i\le j\le m$ such that
\begin{equation}\label{eq:parity-sites}
 S=\sigma(2j+e_m),\qquad W=-\sigma(2i+e_b).
\end{equation}
\end{lemma}
\begin{proof}
Choose $\sigma$ so that $0\le-\sigma W<\sigma S$. A nonnegative sum of signed integer weights with nonnegative weights of total $r$ equals $r-2q$, where $q$ is the sum of the weights carrying a minus sign. It therefore equals $2l+e_r$ for some $0\le l\le r$. Apply this to $\sigma S$ with $m$ unit weights and to $-\sigma W$ with weights $m-1,m-2,\dots,0$. This gives \eqref{eq:parity-sites}, and $2i+e_b<2j+e_m$ forces $i\le j$.
\end{proof}

For fixed $\sigma,j$ the lemma gives at most $j+1$ candidate values of $W$. We may retain all of them in an upper bound since every site in the cover satisfies $WS\le0$. At such a site the Gaussian factor in Theorem~\ref{th:atom} satisfies
\[
 \exp(-2S^2/m)\le G_j,\qquad G_j=\exp(-8j^2/m).
\]
In particular, the constant $8$ incorporates the spacing of the lattice in $S$.

\begin{lemma}\label{lem:gauss-sum}
For every integer $m\ge10^8$,
\[
 \sum_{j=0}^{m}(j+1)G_j\le 0.064m .
\]
\end{lemma}
\begin{proof}
The elementary inequality $\exp(t)\ge1+t$ gives
\begin{equation}\label{eq:gauss-step}
 G_j-G_{j+1}
   =G_{j+1}\big(\exp((16j+8)/m)-1\big)
   \ge (16j+8)G_{j+1}/m .
\end{equation}
For $j\ge128$ one has $j+2\le 0.0635(16j+8)$, since the difference between the right and left sides is $0.016j-1.492$. Thus
\[
 \sum_{j=129}^{m}(j+1)G_j
 \le 0.0635m\sum_{j=128}^{m-1}(G_j-G_{j+1})
 \le 0.0635m .
\]
The first $129$ terms cost at most $129^2$, bounded by $0.0005m$ in the stated range.
\end{proof}

\begin{theorem}\label{th:crossing}
For all sufficiently large $k$,
\[
 \Prob(D_k)\le \frac{29}{100(k+2)} .
\]
\end{theorem}
\begin{proof}
Take $k$ in the eventual range of Theorem~\ref{th:atom} and further require $m\ge10^{32}$. This explicit auxiliary threshold is only used to absorb the error term. By Lemma~\ref{lem:parity-cover} and the pointwise estimate, the total mass for either fixed $\sigma$ is at most
\begin{align*}
 \sum_{j=0}^{m}(j+1)
 \left(\frac{2.26}{m^2}G_j+\exp(-m/10^6)\right)
 &\le\frac{2.26\cdot0.064}{m}
         +(m+1)^2\exp(-m/10^6),
\end{align*}
where we used Lemma~\ref{lem:gauss-sum}. For $z\ge0$, $\exp(z)\ge z^4/24$, so
\[
 (m+1)^2\exp(-m/10^6)
 \le \frac{96\cdot10^{24}}{m^2}
 \le \frac{0.00036}{m}.
\]
The sum of the two coefficients is $0.14464+0.00036=0.145$. Summing over the two signs gives $0.29/m$.
\end{proof}

\section{A sufficient event at a fixed odd degree}

Return to the polynomial $P_n$, now with
\begin{equation}\label{eq:par}
 n=2k+3,\quad t=\lfloor n^{19/20}\rfloor,\quad
 m=\lceil n^{39/80}\rceil,\quad p=n-t .
\end{equation}
In this section $m$ denotes an endpoint threshold for the quadrant walk.
We read the $n+1$ signs in reverse order, writing $a_i=\varepsilon_{n-i}$
and $a'_i=\varepsilon'_{n-i}=(-1)^i a_i$. Impose first the four conditions
\begin{equation}\label{eq:buffer}
 (a_0,a_1,a_2,a_3)=(1,1,1,-1).
\end{equation}
Form the walk of Section~\ref{sec:cone} with
$(x_j,y_j)=(a_{4+2j},a_{5+2j})$, $0\le j<k$. Write
$B_l(a)=\sum_{i<l} a_i$ and similarly for $a'$.
Let $\A_k$ be the event that \eqref{eq:buffer} holds, the walk lies in
$Q_k(m)$, and
\begin{equation}\label{eq:short}
 B_l(a)<2m+1,\qquad B_l(a')<2m+1\qquad(0\le l\le t).
\end{equation}
The final trial event is
\[
 \G_k=\A_k\cap\{Z_p<0.63\log n\},
\]
with $Z_p$ defined in \eqref{eq:two}. All these events are measurable
because they depend on finitely many coordinates.

\begin{lemma}\label{lem:det}
On $\G_k$ inequality \eqref{eq:drop} holds at degree $n=2k+3$.
\end{lemma}
\begin{proof}
The first four partial sums are $1,2,3,2$ for $a$ and $1,0,1,2$ for
$a'$. The even sums that follow are
\[
 B_{4+2j}(a)=2+2U_j,\qquad B_{4+2j}(a')=2+2V_j.
\]
They are at least two on $Q_k$, so the intervening sums are at least
one. This proves \eqref{eq:right} for both original strings. The two
complete sums are at least $2m+2$ on $Q_k(m)$. For $p\le i\le n$,
subtract $B_{n-i}(a)$ or $B_{n-i}(a')$ from the corresponding complete
sum. As $n-i\le t$, \eqref{eq:short} gives \eqref{eq:left}.
Now \eqref{eq:two} gives $M_n\le Z_p+2<0.63\log n+2$.
\end{proof}

\begin{lemma}\label{lem:base}
For every sufficiently large $k$,
\[
 \Prob(\A_k)\ge \frac{0.07865}{k+1}.
\]
\end{lemma}
\begin{proof}
Since $m\le2n^{39/80}$, the ratio $m^2/k$ tends to zero.
For large $k$, Theorem~\ref{th:cone} therefore gives
$\Prob(Q_k(m))\ge 1.26/(k+1)$. Condition \eqref{eq:buffer}
has probability $1/16$ independently of that walk.

For either reversed string, the sum of $l$ signs has exponential
moment $(\cosh s)^l\le e^{ls^2/2}$ at parameter $s$. For $1\le l\le t$,
Markov's inequality with $s=(2m+1)/l$ gives
\[
 \Prob(B_l\ge 2m+1)\le e^{-(2m+1)^2/(2l)}\le e^{-m^2/t}.
\]
The same upper bound is valid for $l=0$, when the event is empty.
We may remove the two failures in \eqref{eq:short} by the union bound,
without any conditioning. Since $m^2/t\ge n^{1/40}$, their total cost
is at most
\[
 2(t+1)e^{-m^2/t}\le2(n+1)e^{-n^{1/40}}\le \frac{0.0001}{k+1}
\]
eventually. For the last inequality, put $x=n^{1/40}$ and use
$x^{80}e^{-x}\to0$. Subtract this loss from $1.26/(16(k+1))$.
\end{proof}

\subsection{The cost of a crossing}

For $0\le l\le k$, let $H_{k,l}$ require only the four leading signs
\eqref{eq:buffer} and survival of the first $l$ pairs. It contains
$\A_k$ and depends on exactly the block available in the interval
$[2k-2l,2k+4)$ of original indices. In particular
\begin{equation}\label{eq:H}
 \Prob(H_{k,l})=\frac1{16}\Prob(Q_l).
\end{equation}
For $j<p$ and $t\ge 5$ use $l=\lfloor(2k-j-2)/2\rfloor$. Then
$2k-2l\ge j+2$. Any event determined by the first $j+2$ signs
is independent of $H_{k,l}$. Indeed, the probability of specifying
the signs on a finite set of $d$ indices is $2^{-d}$. On disjoint
sets the probabilities multiply for each pair of assignments, and
summing gives the assertion for arbitrary events on the blocks.
Since the primed signs have the same joint law, for $e=\varepsilon$
or $\varepsilon'$ we have
\begin{align}
 \Prob(\A_k\cap D_j(e))
 &\le \frac{1.28}{16(l+1)}\Prob(D_j)
 \le c_{k,j},&
 c_{k,j}&=\frac{0.16\,\Prob(D_j)}{2k-1-j}.
 \label{eq:cost}
\end{align}
Here $2(l+1)\ge 2k-1-j$. The expected cost on $\A_k$ gives
\begin{equation}\label{eq:mark}
 0.63\log n\bigl(\Prob(\A_k)-\Prob(\G_k)\bigr)
 \le \E[\ind_{\A_k}Z_p]\le 2\sum_{j<p}c_{k,j}.
\end{equation}

\begin{proposition}\label{prop:summation}
For every sufficiently large $k$,
\[
 2(k+1)\sum_{j<p}c_{k,j}\le0.0493\log n,\qquad
 \Prob(\G_k)\ge\frac{0.0003}{k+1}.
\]
\end{proposition}
\begin{proof}
Choose a fixed $J$ such that Theorem~\ref{th:crossing} holds for every
$j\ge J$, and take $k\ge\max(100,J+1)$ with $t\ge8$.
For $j<J$ the trivial estimate $\Prob(D_j)\le1$ gives
$2(k+1)c_{k,j}\le1$. For $J\le j<p$, partial fractions give
\[
 2(k+1)c_{k,j}
 \le 0.16\cdot0.29\frac{2(k+1)}{2k+1}
   \left(\frac1{j+2}+\frac1{2k-1-j}\right).
\]
The coefficient is at most $0.0468$. Put
$L(j)=\log(j+1)-\log(2k-1-j)$. For $x>1$ we have
$1/x\le\log x-\log(x-1)$ by integrating $1/u$ on $[x-1,x]$.
Consequently the expression in parentheses is at most
$L(j+1)-L(j)$, including at $j=p-1$. The potential is increasing,
so
\begin{align*}
 2(k+1)\sum_{j<p}c_{k,j}
 &\le J+0.0468\bigl(L(p)-L(0)\bigr),\\
 L(p)-L(0)&=\log(p+1)+\log(2k-1)-\log(t-4)\\
 &\le 1.05\log n+2 .
\end{align*}
Indeed, $n^{19/20}<t+1\le2(t-3)$ for $t\ge8$ and
$(t-3)/(t-4)\le2$. Thus $\log(t-4)\ge(19/20)\log n-2$.
Since $0.0468\cdot1.05=0.04914$, the first bound follows as soon as
$\log n\ge10000(J+1)$. The second now follows from
Lemma~\ref{lem:base} and \eqref{eq:mark}, since
\[
 0.07865-\frac{0.0493}{0.63}>0.0003.
\]
\end{proof}

\section{Recurrence along one sign sequence}\label{sec:recur}

Even though the trials use overlapping initial segments, their pairwise
intersections have a bound in terms of the difference of the indices.

\begin{lemma}\label{lem:pairs}
If $i\le j$, then
\[
 \Prob(\G_i\cap\G_j)\le\frac4{(i+1)(j-i+1)}.
\]
\end{lemma}
\begin{proof}
By \eqref{eq:H} and Theorem~\ref{th:cone},
$\Prob(\G_i)\le\Prob(H_{i,i})\le1/(8(i+1))$. This suffices if
$j-i\le1$. Otherwise put $l=j-i-2$. The smallest original sign index
in $H_{j,l}$ is $2j-2l=2i+4$, immediately after the last index read
by $\G_i$. Thus $\G_j\subset H_{j,l}$ and independence give
\[
 \Prob(\G_i\cap\G_j)\le\Prob(\G_i)\Prob(H_{j,l})
 \le\frac1{64(i+1)(l+1)}.
\]
Use $j-i+1=l+3\le3(l+1)$.
\end{proof}

\begin{lemma}[A convolution bound]\label{lem:repeat}
Let $E_i$ be measurable events in a probability space. Let
$w_i\ge0$ with $h_M=\sum_{i<M}w_i\to\infty$. Suppose that for some
$\alpha>0$, for all sufficiently large $i$ and all $j\ge i$,
\[
 \Prob(E_i)\ge\alpha w_i,\qquad
 \Prob(E_i\cap E_j)\le w_iw_{j-i}.
\]
Then $\Prob(\limsup_i E_i)\ge\alpha^2/2$.
\end{lemma}
\begin{proof}
Fix $N$ beyond both thresholds and let $M>N$. Write
$U_N=\bigcup_{i\ge N}E_i$ and $Y=\sum_{N\le i<M}\ind_{E_i}$.
Then
\[
 \E Y\ge\alpha(h_M-h_N),\qquad
 \E Y^2\le 2\sum_{N\le i<M}w_i\sum_{0\le d<M-i}w_d
          \le 2h_M^2 .
\]
The first inequality for the square counts the diagonal twice, which
is harmless. For any $s>0$, the pointwise inequality
$2sY\le Y^2+s^2\ind_{U_N}$ follows by completing a square on $U_N$
and by vanishing elsewhere. Take expectations with $s=2h_M/\alpha$
for $M$ large enough that $h_M>0$. This gives
\[
 4h_M(h_M-h_N)\le2h_M^2+
    \frac{4h_M^2}{\alpha^2}\Prob(U_N).
\]
Divide by $h_M^2$ and let $M$ tend to infinity with $N$ fixed.
Every such $U_N$ has probability at least $\alpha^2/2$. Continuity
from above gives the bound on the intersection of these decreasing
tail unions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Apply Lemma~\ref{lem:repeat} with $E_i=\G_i$, $w_i=2/(i+1)$ and
$\alpha=0.0003/2$. The harmonic series diverges. The two inequalities
are supplied by Proposition~\ref{prop:summation} and
Lemma~\ref{lem:pairs}. The resulting lower bound is
$\alpha^2/2=9/800000000$. By Lemma~\ref{lem:det}, membership in the
limsup entails \eqref{eq:drop} at arbitrarily large odd degrees.
The latter property is itself measurable, since at each degree the
polynomial is determined by finitely many coordinates.
\end{proof}

\section*{Formal proof}
The Lean statement \code{Erdos521.erdos\_521} uses the cardinality of
the set of distinct real roots. The variant
\code{erdos\_521\_with\_multiplicity} uses the cardinality of the root
multiset. The theorem \code{rare\_odd\_degrees} records the measurable
witness and its probability. The problem definitions are taken
from \cite{fc}. The only direct external package is Mathlib.

\paragraph{Lean proof.} \href{https://github.com/dawncx0825/JSP000417-random-real-roots-palomar/blob/a96c404c94a15838ef3a3d365abb6a7bea99315d/Answer.lean}{\texttt{StatementReview.solve521}} passed \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/50790185933}{Palomar mechanical verification} on 21 December 2026. The comparison covers the distinct-root statement. The multiplicity result is a separate theorem in the same source. Xiru An directed the formalization and exposition. OpenAI Codex generated the Lean code and manuscript under that direction.


\begin{thebibliography}{9}
\bibitem{ep} T. F. Bloom (ed.), \emph{Erd\H{o}s Problems}, problem 521.
\href{https://www.erdosproblems.com/521}{erdosproblems.com/521}.
\bibitem{kac} ChatGPT 5.5 Pro (as credited on the manuscript),
\emph{On Erd\H{o}s problem \#521 for Kac polynomials},
29 April 2026. \href{https://web.math.pmf.unizg.hr/~vjekovac/files/Erdos_521_Kac.pdf}{Manuscript hosted by Vjekoslav Kova\v{c}}.
\bibitem{chen} Z. Chen, X. Liu, J. Peng, H. Wang and M. Zhang,
\emph{The limit point set of real roots of random polynomials:
a resolution of Erd\H{o}s problem 521}, 15 November 2026,
\href{https://arxiv.org/abs/2611.16157v2}{arXiv:2611.16157v2}.
\bibitem{fc} The Formal Conjectures Authors, \emph{Erd\H{o}s problem 521}.
\href{https://github.com/google-deepmind/formal-conjectures/blob/9097e2f90e66d2f6244209cb1c07f7120d17ec53/FormalConjectures/ErdosProblems/521.lean}{Formal Conjectures, problem statement}.
\bibitem{kao} M.-C. Kao, \emph{Erd\H{o}s 521, real roots}.
\href{https://github.com/koolkao/left-to-solve-palomar/tree/e8fd8a0999524717fdd3c7d9e06783f2b0261d6a/palomar/erdos-521-real-roots}{Lean development, revision e8fd8a09}, 2026.
See especially \href{https://github.com/koolkao/left-to-solve-palomar/blob/e8fd8a0999524717fdd3c7d9e06783f2b0261d6a/palomar/erdos-521-real-roots/E521/Part6.lean}{Part~6}
and \href{https://github.com/koolkao/left-to-solve-palomar/blob/e8fd8a0999524717fdd3c7d9e06783f2b0261d6a/palomar/erdos-521-real-roots/E521/Part7.lean}{Part~7}.
\end{thebibliography}
\end{document}